\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,longtable,upquote,microtype}
\hypersetup{hidelinks,pdftitle={Minimum trades in Hadamard matrices},
 pdfauthor={Patrick Farrell}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\F}{\mathbb F_2}
\newcommand{\T}{\mathbb T}
\newcommand{\leanrepo}{\href{https://github.com/paf0186/math/tree/eeed27deb12e57cad0e1b1f34b55248b2541fc3b/submitted-lean/minimum-trades}{\nolinkurl{github.com/paf0186/math}, commit \texttt{eeed27d}}}
\newcommand{\OC}{\'O Cath\'ain}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\title{Minimum trades in Hadamard matrices}
\author{Patrick Farrell}
\email{patrick@mulberrytree.us}
\date{}
\begin{document}
\begin{abstract}
We classify the smallest changes that take a real Hadamard matrix to
another one of the same order when the order is four modulo eight.
The changed rows and columns split into groups on which the change
is a diagonal reversal in a skew Hadamard matrix. At these orders we determine
the binary span of rectangular trades and show that it misses
the trade obtained by cycling three rows. At order 20 every rectangular
trade preserves the equivalence class. We test whether one rectangle
can repair a sign matrix and recover the two sides up to complements
when both lengths are odd. We classify the smallest
erasure sets admitting three completions and improve the lower bound
for five. For complex weighing matrices we prove the weight bound on
distance and describe all pairs attaining it.
\end{abstract}
\maketitle

\section{Introduction}
A real Hadamard matrix $H$ of order $n$ is a sign matrix with
$HH\tr=nI$. A trade in $H$ is the nonempty set of positions where
$H$ differs from another such matrix $Y$. Its size is their Hamming
distance. We keep the labels and signs. When comparing pairs we may
apply the same signed row and column permutations to both matrices.
A line is a row or column.

\OC{} and Wanless \cite[Theorem 4 and discussion after Corollary 5]{OW}
proved the lower bound $n$, showed that all affected rows have the same change count and
likewise for columns, and described signed exchanges and skew
diagonals. They also characterized the rectangular cases
\cite[Theorems 7 and 8]{OW}. We show that at the following orders
these examples exhaust the possibilities.

\begin{theorem}\label{th:real}
Let $n\equiv4\pmod8$. The minimum size of a trade in any real
Hadamard matrix of order $n$ is $n$. Exactly the following operations
give trades of that size.
\begin{enumerate}
\item Negate a rank-one rectangle of area $n$, including a whole line.
\item Replace two rows $(u,v)$ by $(s v,t u)$ for any independent
signs $s,t$, or do the same to two columns.
\item Choose one cell in each row and each column. Move them to the
diagonal and make them positive by signs. If in these coordinates
$H+H\tr=2I$, negate the diagonal, giving $-H\tr$.
\end{enumerate}
\end{theorem}

Equal signs in the exchange give rectangles. Opposite signs change
one entry in each perpendicular line.

For a fixed $H$ of these orders the binary span of its rectangular
trades, of all sizes, has dimension $n(n+1)/2$. It misses every
three-cycle of rows, answering \cite[\S3, Question 3]{OW} in the
negative. Even choosing rectangles successively in the current matrix
cannot suffice in general. At order 20 we prove that all rectangular switches
stay in the initial class and exhibit two inequivalent matrices.
For an unknown rectangle of odd lengths, we find a repair from
one row of each Gram matrix.
We prove a gap above the minimum distance, determine all masks attaining
the first threshold for three completions in \cite[Proposition 5.3]{Stuck}
for $n>4$ in this congruence class, and raise the lower bound on
erasures for five completions from $5n/3$ to $(5n+8)/3$.

For complex weighing matrices the minimum distance is the weight,
answering the specific bound in \cite[\S3, Question 5]{OW}. We give
the equality structure and count completions at this threshold.
At full weight the bound is a new proof of
\cite[Theorem 6.3]{CES}. The diagonal uniqueness step gives an
algebraic proof of \cite[Lemmas 5.1 and 5.2]{Shi}. The novelty claims
below are relative to the sources checked in Section~\ref{sec:prior}.

\section{Relation to earlier work}\label{sec:prior}

\subsection*{Support and equality}
Questions 3 and 5 recur in \cite[\S6, Questions 6.3 and 6.5]{BIRS}.
For the real bound we use the support estimate in the proof of
Kline \cite[Lemma 5.1]{Kline}. The corresponding column uncertainty
bound appears in \cite[Lemma 6]{OW} and \cite[Lemma 4]{Bryant}.
The argument in \cite[proof of Theorem 11.5]{Stuck} uses a rank-one
strip at equality to count minimum trades through a cell of a Walsh
matrix. For positive rectangles of
area $n$ disjoint on both sides, the area bound, vanishing sums
and independent phases appear in \cite[Lemma 2.1]{BN}.
Our contribution is the simultaneous grouping on both sides for any
matrix, its converse, the restriction on the compressed order and
the resulting classification and neighbour count. The gap above
$n$ between Hadamard matrices is also new in this comparison.
Henriksson's gap
\cite[Theorem 1.1]{Hen} concerns Gram error of a sign matrix.

For complex entries Crnkovi\'c, Egan and \v Svob
\cite[Theorem 6.3]{CES} proved the distance bound conjectured in
\cite[\S3, Question 2]{OW}. Row negation already gives sharpness
at weight $w$ \cite[\S3, Question 5]{OW}. A report on fourth roots
of unity \cite[\S4.4.2]{Dag} describes skew and mixed skew diagonals.
Shi, Wang, Liu and Wu \cite[Theorem 5.1]{Shi} characterize diagonal
trades for arbitrary complex Hadamard matrices. We use the pair
alternatives and uniqueness of their Lemmas 5.1 and 5.2 after
compression. Our weight bound allows initially
different zero patterns. The new compression for arbitrary supports
gives the completion counts for masks of size $w$.

Liang \cite[Theorem 1.1 and Corollary 3.4]{Liang} proved divisibility
of the number of cells carrying a common free phase by the order,
in particular for rectangular trades. Banica and Pineda Montoya \cite[proof of Theorem 12.5]{BP} give the rank
calculation before they impose commutation with a Fourier matrix.
Indeed their projection is the matrix of changing entries, zero
elsewhere, multiplied on the right by $H^*/n$. This preserves rank.
At size $n$ it already forces the changed part to have rank one.
We give the real rectangle calculation below and recover the free
phase criterion at arbitrary weight.

\subsection*{Generation and switching}
The symmetric difference bound \cite[Corollary 5]{OW} compares two
trades. It does not describe their span. The generators, dimension,
membership test and counterexamples in Section~\ref{sec:real}, and
the order 20 obstruction in Section~\ref{sec:search}, are new in
this comparison. There are three equivalence classes at order 20
\cite[\S6]{Orrick}. We give a direct certificate separating two of them.
Orrick \cite[Propositions 3.2 and 3.4, \S6]{Orrick}
switches closed quadruples and Hall sets. His operations connect the
classes at order 20. A Hall switch changes two regions together,
whereas our graph allows a single rectangle at each step.
We also checked the graph interpretations in
\cite[\S\S3.1 and 3.2]{AP} and \cite[Theorems 5.2 and 5.3]{AEM},
the block operations in \cite[Proposition 5.1 and Theorem 5.3]{CES}
and \cite[Proposition 6.1]{AEM}, and the Butson lifting problem in
\cite[\S1]{Power}. These concern particular operations or constructions.

\subsection*{Erasures}
The nullity estimate, unique recovery below $n$, the list bounds
through $b<5n/3$ holes, the example at $3n/2$ and the diagonal test
are in \cite[Lemma 5.1 and Propositions 5.2 to 5.4]{Stuck}.
We reprove the list bounds needed here. The new assertions concern
necessity and the count of the extremal masks, and the extra $8/3$
before rounding for lists of five. Kline \cite[Theorem 1]{Recovery}
studies random erasures. Peres et al.\ \cite[\S1]{Peres} study
recovery by neural networks. Kolpakov's two notes
\cite[opening statements]{Kol} treat arbitrary errors below half the
order and random sign errors, respectively. These questions differ
from the maximum list size for a prescribed number of holes.

\subsection*{Repair}
Kline \cite[Theorem 1.1]{Kline} proves that $O(n^2/\log n)$ random
observations determine a fixed target with high probability.
His randomized polynomial algorithms recover a fixed target with
high probability under $57.5\%$ random erasures or $14.257\%$ random
sign errors \cite[Theorems 1 and 2]{Recovery}. The listing algorithm
in \cite[Proposition 5.6]{Stuck} handles $O(n)$ prescribed erasures
in polynomial time. For $4\mid n$, Henriksson \cite[Theorem 1.1]{Hen}
proves unique single-entry repair when
$0<\|XX\tr-nI\|_F^2<16(n-2)$. Mark \cite[Lemma 2.3 and \S2]{Mark}
computes the Gram error of a rank-one rectangle reversal and
describes the graph of a rank-two error. The update of the Gram
matrix for any prescribed mask appears in the proof of
\cite[Theorem 7.2]{Stuck}. Our new results in this comparison are
the search with both sides unknown, the recovery formulas for odd
sides and the sharp obstruction to two reversals.

\subsection*{Scope of the search}
We followed citations of \cite{OW} in OpenAlex (work W2113979384)
and OpenCitations, checked the zbMATH Open record 1329.05047 and
searched by topic and question wording. We also checked the bent
sequence papers \cite[\S1]{BentReal}, \cite[\S\S1 to 3]{Bent} and
Sol\'e's accompanying slides \cite{Sole}. We found no corresponding
classification or generation theorem there.
Only abstracts or catalogue entries were available to us for
Mendis's thesis \cite{Mendis}, the separate record W2396094672
for \emph{Compressed sensing and designs: theory and simulations},
Mohnen's thesis \cite{Mohnen} and Kline's earlier paper \cite{Geom}
(see also \cite[Relation to earlier work]{Recovery}). We draw no conclusions
about priority from these records.

\section{Minimum trades and the binary span}\label{sec:real}

\subsection*{Compression at every real order}
Write $R,C$ for the sets of affected rows and columns and $r,c$ for
their sizes. For $i\in R$ let $S_i$ be the changed columns in row
$i$. Regard that row of $(H-Y)/2$ as a column vector $x$. It has
$k=|S_i|$ nonzero signs and is orthogonal to every unchanged row.
Thus
\begin{equation}\label{eq:norm}
 nk=\|Hx\|^2=\sum_{j\in R}|H_{j,*}x|^2\le r k^2.
\end{equation}
Summing $k\ge n/r$ proves the bound. At distance $n$, each
$k=n/r$ and each inner product in the sum has absolute value $k$.
All rows on $R\times S_i$ therefore agree up to sign. Dually, in
each affected column the $n/c$ changed rows are proportional on
all of $C$.

A rank-one sign rectangle of size $p\times q$ can be made positive
by line signs. The sum of its $q$ complete columns has squared norm
$nq$ and contributes $pq^2$ on its $p$ rows. Thus $pq\le n$. At
equality the sum vanishes on all remaining rows. The analogous
row sum vanishes off the rectangle's columns. This proves that
negating the rectangle works, since in a row product across its
boundary the contribution from those columns is zero. If both
sides are proper, both lengths are even by the vanishing sums.

In particular $S_i$ is a whole proportionality class of columns
restricted to $R$. An extra column would violate the area bound.
Thus two such sets are equal or disjoint. Group rows with the same
$S_i$ and pair each group with this set of columns. The row group
is exactly the changed set of any of these columns. The trade is
therefore the union of matched blocks $R_j\times C_j$ with
\begin{equation}\label{eq:sizes}
 |R_j|=a=n/c,\qquad |C_j|=b=n/r,\qquad
 \ell=r/a=c/b=rc/n,\qquad n=\ell ab.
\end{equation}
Within each $R_j$ make the rows identical on $C$ by signs. This
preserves proportionality of columns on $R$, so column signs then
make every block constant. Signing whole groups puts $+1$ on the
matched blocks. With $J_{a,b}$ the all-ones matrix, we have
\[
 H[R,C]=B\otimes J_{a,b},\qquad
 Y[R,C]=(B-2I)\otimes J_{a,b}.
\]
Each $R\times C_j$ has rank one and area $n$. The column sums
vanish off $R$, giving
\[
 H\frac{\one_{C_j}}{\sqrt b}
 =\sqrt{ab}\sum_i B_{ij}\frac{\one_{R_i}}{\sqrt a}.
\]
Taking inner products gives $B\tr B=\ell I$. The same argument
applies to $B-2I$, so subtraction gives $B+B\tr=2I$.

Conversely, given such a submatrix of $H$ with $n=\ell ab$ and
$B$ skew Hadamard, negating the matched blocks works. Inside $R$
the contribution from $C$ is unchanged since $B-2I=-B\tr$.
Across the boundary the sums on each $C_j$ vanish as above.
There are exactly $\ell ab=n$ changes.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:real}]
Write $n=4m$ with $m$ odd. If $1<r<n$, the two lengths $r,n/r$
of a rank-one strip are even and hence twice odd numbers. The same
holds for $c,n/c$ if $1<c<n$. A single affected line is reversed
in full. If $1<r,c<n$, then $\ell=rc/n$ is odd, so $\ell=1$
since two sign rows of odd length cannot be orthogonal.

If $c=n$ and $1<r<n$, then $\ell=r$ is twice an odd number.
A real Hadamard order greater than two is divisible by four.
Indeed, make the first row positive and split the columns by the
second row. The third row balances in each half. Hence $r=2$.
Conjugating by diagonal signs gives the two rows of $B$ as
$(+,+)$ and $(-,+)$. Diagonal reversal interchanges them and
negates one. Undoing the line signs gives an opposite-sign exchange.
Transposition deals with $r=n$ and $1<c<n$. If $r=c=n$, then
$a=b=1$ and the change is a skew diagonal.

Each signed exchange preserves orthogonality and changes half of
each exchanged line. The rectangle and skew diagonal operations
work by the converse above. A line reversal attains the bound.
\end{proof}

\subsection*{Counting neighbours}
For $n>4$ in Theorem~\ref{th:real} let $q(H)$ count the rank-one
rectangles of area $n$ with both lengths greater than two, and $s(H)$
the admissible permutation diagonals. In other words a permutation
$p$ contributes to $s(H)$ when
\begin{equation}\label{eq:skew}
 H_{i,p(i)}H_{j,p(i)}H_{i,p(j)}H_{j,p(j)}=-1\qquad (i\ne j).
\end{equation}
Indeed these are the skew equations after making the chosen cells
positive. There are
\begin{equation}\label{eq:neighbours}
 2n+8\binom n2+q(H)+s(H)
\end{equation}
labelled neighbours at distance $n$. Indeed a rectangle with two
rows uses precisely their agreement or disagreement half, so is
already counted among the four exchanges on that pair. The same
holds for columns. The remaining supports are distinct, since
$n/2>2$. At $n=4$ the two directions double count the squares.
For $n=4p$ with $p$ an odd prime, evenness of both proper sides
gives $q(H)=0$. Thus only the transpose class can be a different
class at minimum distance, and only if $s(H)>0$.

\subsection*{Rectangular trades of arbitrary area}
A rectangle is a Cartesian product of nonempty subsets of the two
index sets. It is a trade if negating it preserves the Hadamard
condition. In this subsection $R,C$ are its two sides.
The necessary and sufficient test of \cite[Lemma 3(2)]{OW} is
\begin{equation}\label{eq:cross}
 \sum_{j\in C} H_{ij} H_{kj}=0\qquad(i\in R,\ k\notin R),
\end{equation}
since these are exactly the contributions negated in products of
different rows. Either side may be complemented when
proper, since this just adds line reversals. Also
\begin{equation}\label{eq:rank}
 \operatorname{rank}H[R,C]=rc/n.
\end{equation}
Indeed $H_{*,C}H_{*,C}\tr/n$ is an orthogonal projection and
\eqref{eq:cross} makes it block diagonal across $R,R^c$. With
$A=H[R,C]$, its first block $AA\tr/n$ is a projection of trace
$rc/n$ and rank $\operatorname{rank}A$. This proves the real case
of the divisibility in \cite[Corollary 3.4]{Liang}.

\begin{theorem}\label{th:binary}
For every real Hadamard matrix $H$ of order $n\equiv4\pmod8$, the
binary span of the indicators of its rectangular trades has dimension
$n(n+1)/2$. Whole lines and ordinary row transpositions generate it.
For an actual trade with indicator $M$, membership is equivalent to
\[
 (M_i+M_a)\cdot(M_j+M_a)=0\quad\text{over $\F$ for all $i,j$},
\]
where $M_i$ denotes row $i$ and $a$ is any fixed row index.
Among minimum trades the span contains exactly those other than
skew diagonals. Cycling any three rows gives a trade outside the span.
\end{theorem}

\begin{proof}
Encode minus signs by $N=(J-H)/2$ before reduction modulo two.
Use separate row and column copies of
$V=\one^\perp/\langle\one\rangle$ over $\F$. The dot product is
nondegenerate there, since the radical on even vectors is the line
of ones. A binary matrix $M$ whose row parities are constant and
whose column parities are constant induces a map $\bar M$ from
column $V$ to row $V$. Indeed $M$ maps ones to a constant and
even vectors to even vectors. The two parities need not agree.
Transpose induces the adjoint. The kernel of $M\mapsto\bar M$
on these matrices is the span of whole lines. Vanishing means
each column differs from the first by a constant vector, giving
dimension $2n-1$ for the kernel.

Two distinct lines of $H$ in the same direction differ in $n/2$ positions,
so $N$ has constant parities. Its induced map is an isometry.
In fact $N\tr(e_i+e_n)$ has weight $n/2$ for $i<n$ and two such
vectors with different $i$ have intersection $n/4$, since their sum
also has weight $n/2$. These dot products agree with those of the
generators $e_i+e_n$ because $n/4$ is odd.

Let $M=uv\tr$ indicate a rectangular trade with both sides proper.
By \eqref{eq:cross}, $c$ is even and two rows across the boundary
disagree $c/2$ times on $C$. Comparing rows on the same side with
a common row on the other side, and then transposing, gives
\begin{equation}\label{eq:recover}
 Nv\equiv(c/2)u,\qquad N\tr u\equiv(r/2)v
 \pmod{\langle\one\rangle}.
\end{equation}
Here $r$ too is even. Both indicator classes are nonzero, so
invertibility gives $r,c\equiv2\pmod4$. Thus either side determines
the other up to complement. In particular
$\bar M\bar N\tr=\bar u\bar u\tr$ is self-adjoint, where
$\bar u\tr$ denotes pairing with $\bar u$. Rectangles with a full
side are sums of lines. Hence constant parities and self-adjointness
of $\bar M\bar N\tr$ are necessary for the entire span.

Conversely ordinary row transpositions give all the operators
$\bar u\bar u\tr$ for $u=e_i+e_j$, since the switched columns are
the disagreement half. The classes of $e_i+e_n$, $1\le i\le n-2$,
form a basis of $V$, and their pair sums are also available.
In this basis, with invertible Gram matrix $G$, the operators have
matrices $xx\tr G$. Expanding $(x+y)(x+y)\tr$ for basis vectors
shows that they span all $SG$ with $S$ symmetric. These are exactly
the self-adjoint maps, since $(SG)\tr G=G(SG)$ is equivalent to
$S\tr=S$. Including the kernel proves sufficiency and gives
\[
 2n-1+(n-2)(n-1)/2=n(n+1)/2.
\]

For an actual trade $M=N+N'$, both sign encodings are isometries
on $V$. Therefore
\[
 \bar M\bar M\tr=\bar M\bar N\tr+\bar N\bar M\tr.
\]
Self-adjointness is equivalent to vanishing of the left side.
Pairing against $e_i+e_a,e_j+e_a$ gives the stated test.
A permutation diagonal has $\bar M\bar M\tr=I\ne0$. The other
minimum trades are rectangles or exchanges with added lines.
Finally, for a three-cycle $P$ on rows we have $N'=PN$, so
$\bar M\bar N\tr=I+\bar P$. The induced permutation has order
three since it moves the class of a pair within the cycle. Its
adjoint is its inverse, which differs from itself.
\end{proof}

\section{Successive switches}\label{sec:search}

Join two real equivalence classes if a rectangular trade of any
area takes a matrix in one to a matrix in the other. Equivalence
means independent signed permutations of rows and columns. These
transport every available rectangle, so it suffices to test one
representative. A path can choose a new rectangle at each step.

\begin{proposition}\label{pr:twenty}
In every real Hadamard matrix of order 20, a rectangular trade
either has a full side or, up to complementing a side, exchanges
two rows or two columns with equal signs. Every rectangular trade
therefore preserves the equivalence class.
\end{proposition}

\begin{proof}
A full side gives line negations. Otherwise complement each side
if needed so that $r,c\le10$. This changes the result only by
line signs. By \eqref{eq:recover} the possible lengths are $2,6,10$.
If $r=2$, the bound $rc\ge20$ forces $c=10$. This is a rank-one
rectangle by Section~\ref{sec:real} and uses precisely the agreement
or disagreement half of the pair. The same applies if $c=2$.

Suppose $r,c\in\{6,10\}$. Fix $i\in R$ and put
$d_j=\sum_{p\in C}H_{ip}H_{jp}$. By \eqref{eq:cross}, $d_j=0$
off $R$. Within $R$ the restricted distances from $i$ are even by
\eqref{eq:recover}, so $d_j\equiv2\pmod4$. For distinct
$j,k\in R\setminus\{i\}$ we have
\[
 |d_j|+|d_k|\le10.
\]
Indeed, sign the rows $j,k$ to make both inner products nonnegative.
A column contributes positively to the sum only where both rows
agree with $i$. Exactly five columns in the entire matrix have
these two relative signs by orthogonality, each contributing two
if selected. Thus no $|d_j|$ with $j\ne i$ in $R$ can be ten, and
at most one can be six. Since $d_i=c$, taking the squared norm of
$H$ applied to row $i$ restricted to $C$ and zero elsewhere gives
\[
 20c-c^2=\sum_{j\in R\setminus\{i\}}d_j^2
 \le 36+4(r-2)\le68.
\]
The left side is 84 or 100, a contradiction.
\end{proof}

\begin{corollary}\label{co:path}
At order 20, every sequence of rectangular trades and signed
permutations of lines preserves the initial equivalence class.
There are two Hadamard matrices which cannot be joined by such a
sequence.
\end{corollary}

\begin{proof}
Induct on the number of operations. Each step preserves the class by
Proposition~\ref{pr:twenty} or by definition, and signed permutations
compose. To prove the second assertion we give explicit matrices
$P,W$. Number the lines from zero. Encode each row as the sum of
$2^p$ over columns $p$ containing a minus sign. Read each list in
row order.
\begin{verbatim}
P = [      0, 649753, 250931, 501861, 1003721,
      958867, 869159, 689743, 330911,  661821,
      275067, 550133,  51691, 103381,  206761,
      413521, 827041, 605507, 162439,  324877]
W = [1014348, 507174, 777859, 912721,  980152,
      984461, 508118, 761963, 889397,  953114,
      439233, 727536, 364264, 706404,  877474,
      411681, 206352, 119048, 567428,  791618]
\end{verbatim}
In each list the bitwise exclusive or of any two different rows
has ten set bits. Thus both matrices are Hadamard.

For a cell $(a,b)$ in a matrix $X$, take all row triples $i,j,k$.
Set $v_p=X_{ap}X_{ip}X_{jp}X_{kp}$ and record
$v_b\sum_p v_p$. Column signs cancel in each $v_p$ and row signs
cancel in the product. Permuting lines only relabels the cells and
triples. At $(0,0)$ in $P$ the value $-12$ never occurs. In $W$
it occurs at every cell.

Here are complete instructions to verify the last calculation.
For each of the two lists initialize twenty empty sets $E_a$. For
each $a,i,j,k$ take the bitwise exclusive or $z$ of the four rows.
If $z$ has four set bits, put their indices into $E_a$. If it has
sixteen, put the indices of its unset bits into $E_a$, considering
only the low twenty bits. These are exactly the columns $b$ giving
$-12$, since $\sum_p v_p$ is twenty minus twice the number of set
bits. One gets $0\notin E_0$ for $P$ and all twenty columns in
every $E_a$ for $W$. This separates the classes.
\end{proof}

The corollary gives a negative answer to the iterative reading of
\cite[\S3, Question 3]{OW}.

\section{Repair by reversing a rectangle}\label{sec:repair}

Let $X$ be a sign matrix of positive order $n$ which is not Hadamard.
We seek a Hadamard matrix obtained by reversing the signs on some
$R\times C$. Call this a repair. The whole compressed pattern of
Section~\ref{sec:real} cannot repair $X$. Indeed reversing the
matched blocks replaces $B$ by $-B\tr$. Changing row signs gives
$B\tr$, again skew Hadamard. If the result were Hadamard, applying
the converse of the compression argument to it would make $X$
Hadamard too.

Write $d_{ij}(C)=\sum_{p\in C}X_{ip}X_{jp}$ and $d_{ij}$ for
the full sum. Reversal preserves row products within $R$ and
within its complement. Across the cut it replaces $d_{ij}$ by
$d_{ij}-2d_{ij}(C)$. Thus \eqref{eq:cross} preserves the entire
Gram matrix. For repair the condition across the cut is instead
$2d_{ij}(C)=d_{ij}$, and all products of distinct rows within
either part must already vanish. These conditions suffice as well.

Join distinct rows $i,j$ when $d_{ij}\ne0$. Define the column graph
by transposing $X$. The following test allows arbitrary areas and
makes no rank assumption.

\begin{theorem}\label{th:repair}
For a prescribed row set $R$ define
\[
 A_{pq}=\sum_{i\in R}X_{ip}X_{iq},\qquad
 B_{pq}=\sum_{i\notin R}X_{ip}X_{iq}.
\]
A repair on $R$ exists exactly when there are signs $x_p$ with
\begin{equation}\label{eq:repair}
 A_{pq}x_px_q+B_{pq}=0\qquad(p\ne q).
\end{equation}
One assignment obtained by propagating signs on the edges
$A_{pq}\ne0$ suffices to test existence. If successful it gives
all solutions by simultaneous negation on arbitrary components
of this graph.

With both sides unknown, take for $R$ one colour of each proper
two-colouring of the row graph, fixing the colour of a reference
row. If this graph has $k$ components, including isolated vertices,
at most $2^{k-1}$ tests suffice. The split inner products in these
tests use at most $2^{k-1}n^3$ summands in total.
\end{theorem}

\begin{proof}
Take $C=\{p:x_p=-1\}$. The left side of \eqref{eq:repair} is the
new column product. The norms are automatic and the matrix is square.
If $A_{pq}=0$, we need $B_{pq}=0$. Otherwise $-B_{pq}/A_{pq}$ must
be a sign and it fixes $x_q$ given $x_p$. Assign one vertex sign
per component and propagate along a spanning tree. Test the assignment
on all pairs. For any solution, its pointwise ratio to the assignment
is constant along each tree edge, hence on the entire component.
Consequently a failed test excludes every solution, and all component
sign choices work after a successful test.

A row edge must cross the cut since its product changes. Thus every
repair gives a proper colouring. Complementing $R$ adds only whole
column negations, so we may keep the reference row outside $R$.
Each component is coloured once the colour at one vertex is fixed.
This gives the claimed bound. For each ordered pair of columns the
two sums use $n$ terms altogether. Counting even the diagonal pairs
gives $n^3$ terms per test.
\end{proof}

\begin{corollary}\label{co:odd}
If a repair has odd width, the neighbours of any row give its
row set up to complement and suffice as the row set for repair.
If both lengths are odd, the neighbours of any row and any column
give a repair. These two lists of inner products use $2n^2$ summands.
If a Hadamard matrix was damaged on a rectangle of odd lengths
both below $n/2$, choosing the smaller part in each direction
recovers that matrix exactly.
\end{corollary}
\begin{proof}
At odd width every $d_{ij}(C)$ is odd, so every cross pair is
an edge. There are no edges inside a part. The neighbours therefore
give the opposite part. Apply this also to the transpose. Either
side may be complemented since this only adds line negations.
Each reference line requires $n$ inner products of length $n$.
Under the size restriction the smaller sides are exactly the damaged
ones, and reversing twice is the identity.
\end{proof}

\begin{proposition}\label{pr:three}
Five pairwise nonorthogonal rows preclude repair by two or fewer
rectangle reversals, even with arbitrary intermediate sign matrices.
Three can suffice.
\end{proposition}
\begin{proof}
Each row has two membership bits. Two of the five rows have the
same bits, so neither reversal changes their product. For sharpness
take the order eight matrix with row codes
\[
 (0,171,207,100,244,90,60,150).
\]
No two of the first five rows differ in four positions. Reverse
$\{1,2\}\times\{0\}$, $\{2,3\}\times\{1\}$ and
$\{4\}\times\{2\}$. The codes become
$(0,170,204,102,240,90,60,150)$, with every two differing in four
positions.
\end{proof}

For instance, the bad group in the proof of \cite[Lemma 7.1]{Stuck}
has Gram error block $m(J_5-I_5)\otimes I_4$, $m>0$. Fixing the
second index gives five such rows. With one bad group
\cite[Theorem 7.2]{Stuck} gives a repair in at most $10n$ individual
changes.

\section{Distances and erasures}\label{sec:holes}

\begin{proposition}\label{pr:gap}
At every real Hadamard order $n\ge8$, a trade larger than $n$ has
size at least $n+4$.
\end{proposition}

\begin{proof}
The row change counts all have the same parity. Indeed the products
of two rows change sign on the symmetric difference of their
change sets. The products there must sum to zero. The same holds
for columns, and the distance is even since $n$ is even.

Suppose the distance is $n+2$. Let $k,l$ be the least positive row
and column counts, respectively. By \eqref{eq:norm},
$n\le rk\le n+2$, and $rk$ has the parity of the total distance.
Thus $rk$ and $cl$ each belong to $\{n,n+2\}$.

If $rk=n+2$, every affected row changes $k$ times. Since $n$ does
not divide $n+2$, some row is unchanged and $k$ is even. In the
notation of \eqref{eq:norm} the deficit for any changed row is
\[
 \sum_{j\in R}(k^2-|H_{j,*}x|^2)=rk^2-nk=2k.
\]
Each positive term is at least $k^2-(k-2)^2=4(k-1)$, so $k=2$
and $r=n/2+1$. For each changed pair of columns in a row, their
entrywise product is constant on the $n/2-1$ unchanged rows by
orthogonality to $x$. Sign these product vectors to be positive
there. Each is balanced and thus positive in just one more position.
Two such vectors differ in at most two places. Pairs sharing exactly
one column would instead differ in $n/2$ places by orthogonality.

The distinct pairs therefore partition the affected columns.
Both columns of each pair have count equal to its multiplicity
among the changed rows. The multiplicities sum to the odd number
$r$, so one is odd. Column parity makes them all odd and all columns
affected. But then there are $n/2$ pairs, an even number, a
contradiction. Transposition excludes $cl=n+2$.

Now $rk=cl=n$. By parity there is one exceptional row of count $k+2$
and one exceptional column of count $l+2$. Choose an ordinary changed
row meeting the exceptional column, possible since $l+2\ge3$. Its
set $S$ of $k$ changes gives equality in \eqref{eq:norm} for both
$H$ and $Y$, using the same $x$ up to sign. Each row of both strips
on $R\times S$ is therefore $x\tr|_S$ up to sign. All columns of
$S$ have identical change sets. Uniqueness of the exceptional
column gives $k=1$, and dually $l=1$.

Two ordinary rows now change only in the exceptional column $j$.
For any $p\ne j$ used by another ordinary row, compare its dot
product with each of these two rows before and after the trade.
The products at $j,p$ must cancel in each comparison. Thus the
two rows have the same ratio between their entries at $p$ and $j$.
Only the three columns used by the exceptional row could be missed.
Proportionality on at least $n-3>n/2$ columns is impossible.
\end{proof}

The gap is sharp at order 12. In the row encoding of
Section~\ref{sec:search} take
\begin{verbatim}
[1142,4095,1811,3621,3147,2199,303,605,1209,2417,739,1477]
[   6,2959,1811,3621,3147,2193,297,605,1215,2423,739,1477]
\end{verbatim}
Within each list distinct rows differ in six positions. Between
the lists the first two rows change in four places each and rows
$5,6,8,9$ in two places each. All other rows agree.

\subsection*{The first masks with three completions}
An erasure mask specifies the cells whose values are hidden.
A completion agrees with all observed entries. Below $n$ holes a
real completion is unique if it exists. With exactly $n$ holes any
second completion must reverse every hole, so Theorem~\ref{th:real}
tests for it at the stated orders.

\begin{theorem}\label{th:holes}
Suppose $n\equiv4\pmod8$ and $n>4$. Three distinct real completions
require at least $3n/2$ holes. For any fixed completion $H$, equality
holds with at least three completions exactly when the mask erases
a whole row and the agreement or disagreement half of another row
with it, or the transpose of this pattern. There are
$8\binom n2$ such masks for $H$, each giving exactly four completions.
\end{theorem}

\begin{proof}
A hole can separate at most two of the three pairs of completions.
Their distances sum to at least $3n$. At equality every distance
is $n$ and each hole separates two pairs. Relative to the first
completion the other two give minimum trades $T,U$ covering the
holes, with $|T\cap U|=n/2$ since $|T\mathbin{\triangle}U|=n$.

We show that $T,U$ lie on a common pair of rows or a common pair
of columns. Count equal-sign exchanges as rectangles. The following
cases include their transposes.

A permutation diagonal meets a rectangle of area $n$ in at most
$\sqrt n$ cells and an opposite-sign exchange in at most two.
If two diagonals meet in $n/2$ cells, their symmetric difference
meets exactly $n/2$ rows and $n/2$ columns. As a minimum trade
between the other completions it would have to be a rectangle by
Theorem~\ref{th:real}, yet $(n/2)^2>n$.

For two rectangles of heights $p,p'$, let the row and column
intersections have sizes $x,y$. Make the row and column of a
shared cell positive. Both rectangles are then positive. The
inner product of the two sums of complete rows is $nx$ by
orthogonality, and $pp'y$ by the vanishing sums off the rectangles.
Since $xy=n/2$, we have $2x^2=pp'$. If all sides are proper, the
right side is divisible by four but not eight, impossible on the
left. A whole row can meet another rectangle in $n/2$ cells only
if it belongs to a rectangle of height two.

An opposite-sign row exchange meets a rectangle in at most its width,
leaving heights one and two. A whole row has to participate in the
exchange. At height two every column of the rectangle must contribute
a changed cell in its two rows. If just one row is shared, it changes
throughout the rectangle. Its prescribed relative sign halves with
two different partners then coincide, making the partners proportional.
Hence both rows are shared.

Two opposite-sign row exchanges on distinct pairs meet in at most
$n/4$ cells. If they share a row, the two prescribed relative signs
against that row occur together $n/4$ times, by orthogonality of the
three rows. A row and a column exchange of this type meet in at most
two cells. This proves the assertion.

For a common row pair, split each row into the agreement and
disagreement halves. The two row reversals and four signed exchanges
select precisely the six possible pairs of these four parts. The
two trades meet in one part, so erase three parts together. Conversely
any two of three erased parts can be reversed, giving three further
completions. Five would require total pair distance at least $10n$,
but a hole separates at most six of ten pairs. Choose the direction,
the unordered pair, the fully erased line and the half. All these
choices are recovered from the mask and $H$, giving the count.
\end{proof}

\begin{corollary}\label{co:five}
Under the hypotheses of Theorem~\ref{th:holes}, five distinct
completions require at least $\lceil(5n+8)/3\rceil$ holes.
\end{corollary}

\begin{proof}
Suppose there are $b<2n$ holes. Join two completions when they
differ in $n$ positions. In a triangle the varying positions number
$3n/2$ since each separates two pairs. Apply Theorem~\ref{th:holes}
with just these positions erased. They are one row and half another,
after transposition if necessary. Fewer than $n/2$ holes remain
outside this pair.

Compare a further completion with the first vertex. If it changes
$p>0$ outside rows, each costs at least $n/(p+2)$ by
\eqref{eq:norm}. Thus $pn/(p+2)<n/2$ and $p=1$. The new outside
row lies in the span of the three old rows by orthogonality to
the remaining rows. The only sign vectors there are the rows
and their negatives. Indeed make the first row positive. The
other two exhibit all four sign pairs, so the coefficients of a
sign vector satisfy $(x\pm y\pm z)^2=1$ for all choices. Comparing
the four equations gives $xy=xz=yz=0$. Changing the outside row
would therefore cost at least $n/2$, a contradiction.

Every completion consequently acts on the pair by a signed
permutation, by the same argument in two dimensions. The second
row has a known entry, leaving at most four such permutations.
Thus five completions give a triangle-free graph. It has at most six
edges. For maximum degree at most two sum the degrees. Otherwise
the neighbours of a vertex of maximum degree are independent,
giving at most six edges for degree three and four for degree four.

At least four of the ten distances are therefore at least $n+4$
by Proposition~\ref{pr:gap}. A hole separates at most six pairs,
so $6b\ge10n+16$. For $b\ge2n$ the conclusion follows from $n\ge12$.
\end{proof}

Erasing two rows gives at least eight signed permutations. The exact
threshold for five between this upper bound and Corollary~\ref{co:five}
remains undetermined here.

\section{Complex weighing matrices}\label{sec:complex}
Write $\T=\{z\in\mathbb C:|z|=1\}$. A complex weighing matrix of
positive order $n$ and positive weight $w$ has entries in
$\{0\}\cup\T$ and satisfies $HH^*=wI$. Thus $H^*H=wI$ as well.
A difference counts once even when one entry is zero.

\begin{theorem}\label{th:weight}
For any such $H$ the minimum distance to another weighing matrix
of the same order and weight is $w$. At equality the zeros are
unchanged. The pairs at distance $w$ are precisely the following.
Choose $\ell$ disjoint row groups of size $a$ and $\ell$ disjoint
column groups of size $b$, with $\ell ab=w$. After common
permutations and unit line scalings, the submatrices on their
unions are
\[
 B\otimes J_{a,b},\qquad
 \bigl(B+\operatorname{diag}(z_i-1)\bigr)\otimes J_{a,b},
\]
and all other entries agree. Here $B$ is a complex Hadamard matrix
of order $\ell$ with diagonal one, and $z_i\in\T\setminus\{1\}$
satisfy
\begin{equation}\label{eq:phase}
 z_i+\lambda_{ij}\overline{z_j}=1+\lambda_{ij},\qquad
 \lambda_{ij}=B_{ij}B_{ji}\qquad(i\ne j).
\end{equation}
In particular every such replacement in $H$ works.
\end{theorem}

\begin{proof}
For distinct $H,Y$ keep $R,C,r,c,S_i,k$ as in
Section~\ref{sec:real}. In a changed row put $d_q=H_{iq}-Y_{iq}$
and choose $p$ maximizing $|d_p|$. Write $z=d_p\ne0$. Unchanged
rows are orthogonal to $d$, so $H^*H=wI$ gives
\begin{equation}\label{eq:max}
 wz=\sum_{j\in R}\sum_{q\in S_i}
 d_q\overline{H_{jq}}H_{jp}.
\end{equation}
Each term has modulus at most $|z|$, giving $rk\ge w$. Summing
over changed rows gives the bound. Negating any row attains it
since its squared norm counts its nonzeros.

At equality $rk=w$ in each changed row. Multiply \eqref{eq:max}
by $\bar z$ and take real parts. Every summand before multiplication
must equal $z$. Thus $|H_{jq}|=1$ throughout $R\times S_i$ and
$d_q=zH_{jq}\overline{H_{jp}}$ there. The same argument applies
to $Y$ with the same $d$, and to the transposed pair. In particular
there is no change of zero pattern, and each strip consists of
proportional rows of units for both matrices.

A rank-one rectangle of units of size $u\times v$ has $uv\le w$
by the column sum argument of Section~\ref{sec:real} after unit
scalings. At equality those sums vanish off the selected rows.
If two sets $S_i$ meet, their union gives such a rectangle on $R$,
since the strips share a unit column. Hence they coincide. Grouping
as in \eqref{eq:sizes}, with $w$ replacing $n$, gives
$a=w/c$, $b=w/r$ and $\ell ab=w$. Within each row group all rows
of $H$ are proportional on $C$ by the transposed argument, and
likewise for the columns. Normalize as before to obtain
$B\otimes J_{a,b}$ with diagonal blocks positive. The ratios $Y/H$
on each matched block are constant along rows by the common direction
$d$ and constant along columns by transposition. This gives a single
phase $z_i\ne1$ per matched block.

As in the real case, $H$ acts on the normalized column indicators
with matrix $\sqrt{ab}\,B$ in the normalized row indicators.
Hence $B^*B=\ell I$, and the same calculation holds for the
modified matrix. In the $(i,j)$ row product the change is
\[
 (z_i-1)\overline{B_{ji}}+ B_{ij}(\overline{z_j}-1).
\]
Multiplication by $B_{ji}$ gives \eqref{eq:phase}. Conversely these
equations preserve all compressed row products, including the
unchanged norms since $|z_i|=1$. In the original matrix this
preserves the contribution on $C$ for all rows in $R$, including
pairs in the same group. Across the boundary every relevant column
sum vanishes off $R$. This proves the Gram identity and the number
of changed entries is $\ell ab=w$.
\end{proof}

The bound and the attaining row negation apply also to real weighing
matrices. At full weight the theorem gives all minimum complex
Hadamard trades.

\begin{proposition}\label{pr:complex}
Suppose at most $w$ holes admit two distinct complex weighing
completions of weight $w$. There are exactly $w$ holes. They are
the matched blocks of Theorem~\ref{th:weight}. With one completion
fixed and normalized as there, the completions are parametrized by
all unit solutions of \eqref{eq:phase}, now allowing ones.
For $\ell=1,2$ they form a circle, respectively $(z)$ and
$(z,\bar z)$ for $z\in\T$. For $\ell\ge3$ there are exactly two,
both real in the original coordinates if one is real.
An arbitrary common phase on the holes works exactly for $\ell=1$.
\end{proposition}

\begin{proof}
The distance bound forces the two matrices to differ at every hole.
The hole sets of the affected rows are the column groups, and
equality of those sets recovers the row groups up to a common
relabelling. Thus the same normalization of the first completion
works against every other. Theorem~\ref{th:weight} gives necessity
and sufficiency, since a single $z_i=1$ forces all to be one.
Each phase is read from a nonempty block. For $\ell=1$ there is
no equation. For $\ell=2$ orthogonality gives $\lambda_{12}=-1$.

For larger $\ell$ we give an algebraic proof of the diagonal
alternatives of Shi et al.\ \cite[Lemmas 5.1 and 5.2]{Shi}.
Two units with nonzero sum $s$ have product $s/\bar s$, so their
unordered pair is determined by the sum. If some $\lambda_{ij}\ne-1$,
the two summands on the left of \eqref{eq:phase} must therefore be
$1,\lambda_{ij}$ in some order. In a nontrivial solution
$z_i=z_j=\lambda_{ij}$, which determines every other phase by the
equations involving $i$. If all $\lambda_{ij}=-1$, every phase is
the conjugate of every other. Three distinct indices force all phases
to agree and be real, leaving only $-1$ as the alternative.
Conjugation fixes a real starting completion and preserves its set
of completions, so fixes the unique alternative. Finally, with any
two indices a common phase $z$ must satisfy
$(z-1)(z-\lambda_{ij})=0$, which cannot hold for all $z\in\T$.
\end{proof}

\appendix
\section{Lean verification}\label{sec:lean}

The Lean project is in \texttt{submitted-lean/minimum-trades} at
\leanrepo. All numbered results are machine checked. The table gives
each declaration in \texttt{Audit.lean}, grouped by result.
Files are relative to \texttt{Switch/}. The namespace is
\texttt{Switch} followed by the suffix in the table, if any.
The names in the last column are relative to that namespace.

\subsection*{Scope and conventions}
Real matrices use integer entries and \texttt{Matrix.IsHadamard}.
The entry condition says precisely that each integer is a sign.
The converse in \texttt{minimum\_iff} assumes only signs for $Y$.
It tests a diagonal by
\eqref{eq:skew}. The proof of the dimension uses row differences.
The quotient in the self-adjoint criterion is represented by even
vectors vanishing at a chosen coordinate. Rectangular generators
include the zero vector, which does not affect the span.
The predicate \texttt{Fits} requires agreement with $H$ on observed cells.
The three-completion predicate includes $H$ itself, while the
five-completion predicate takes any five distinct completions.

For Proposition~\ref{pr:twenty}, \texttt{Masked} says the difference
set is the given product. Both theorems separately require each
factor to be nonempty.
The conclusion of \texttt{rectangles} gives a full side or a pair
up to complement with the opposing side exactly a relative sign half.
The theorem \texttt{equivalent} supplies the signed permutations.
The type \texttt{Path} permits arbitrary intermediate signed
permutations. For Corollary~\ref{co:path}, \texttt{Clear} means that
some cell avoids $-12$. The kernel checks every triple at the first
cell of $P$ and a witness triple for each cell of $W$. The two order
20 Grams and the order 12 example also use kernel reduction.

For complex entries \texttt{W} requires positive weight, entries
zero or unit, and the row Gram. The theorem \texttt{attained} takes
a row index, available at positive order. The empty matrix would
satisfy the Gram equation for all weights and have no neighbour.
The predicate \texttt{Blocks} gives the original unit line factors
and the compressed entries. The predicate \texttt{Paint} multiplies
each matched block by its prescribed phase and fixes all other cells.
The conclusion of \texttt{weight\_iff} includes the converse without
a Gram hypothesis on $Y$. The circle statement gives a bijection of sets.

For Theorem~\ref{th:repair}, \texttt{Spans} requires that the edges
on which the proposed signs give the prescribed products connect
each component. This includes propagation along any spanning forest.
The final test checks every equation, including zero coefficients
and impossible sign ratios. The bound accepts any set of roots
meeting all components. The counts refer to summands in the stated
inner products. They do not include graph traversal or verification
of an input promise. The obstruction in Proposition~\ref{pr:three}
is proved for any five such rows. In the order eight example,
\texttt{first\_five} verifies that rows zero through four are pairwise
nonorthogonal. This is also a conclusion of \texttt{needs\_three}.
The example of a Gram block
from \cite[proof of Lemma 7.1]{Stuck} is a literature comparison.

\subsection*{Build and audit}
The project uses Lean 4.38.0-rc2 and Mathlib commit
\par\noindent
\texttt{3b556f815b813d7d43e156c4ffc2c07abb413ce0}.
From the repository root the commands are
\begin{verbatim}
cd submitted-lean/minimum-trades
mods=$(awk '/^public import Mathlib[.]/ {print $3}' Switch/*.lean)
lake exe cache get $(echo "$mods" | sort -u)
lake build
lake env lean Audit.lean
\end{verbatim}
Of the 221 entries, four use only \texttt{propext}. The others use \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. No hypothesis
from a paper is assumed.

\begingroup
\footnotesize
\setlength{\tabcolsep}{3pt}
\newcommand{\audit}[3]{&\texttt{#1}&\texttt{#2.lean}&\texttt{\detokenize{#3}}\\}
\begin{longtable}{@{}llll@{}}
\toprule
Result (checks)&Suffix&File&Declarations\\
\midrule
\endhead
\addlinespace
Thm.~\ref{th:real} (12)\audit{}{Basic}{had_of_dot, parseval}
\audit{}{Bound}{row_bound, distance, exact_row}
\audit{}{Bound}{saturated}
\audit{}{Strip}{same_cols, strip_orth}
\audit{}{Shape}{proper_rect, at_most_two}
\audit{}{Classification}{classify}
\audit{}{Converse}{minimum_iff}
\addlinespace
Compression (22)\audit{RealBlocks}{RealBlocks}{embed_gram, embed_distance, unit_sign}
\audit{RealBlocks}{RealBlocks}{weighing, had_of_gram, Factors.blocks}
\audit{RealBlocks}{RealBlocks}{paint_negate, signs_negate, skew_iff}
\audit{RealBlocks}{RealBlocks}{label_mem, factor, eq_negate, compress}
\audit{RealBlocks}{RealBlocks}{Compression.converse, minimum_iff}
\audit{RealBlocks}{RealBlocks}{mask_iff, affected_rows, affected_cols}
\audit{RealBlocks}{RealBlocks}{Compression.products, Compression.sizes}
\audit{RealBlocks}{RealBlocks}{Compression.entries}
\audit{RealBlocks}{RealBlocks}{Compression.column_sum}
\addlinespace
\eqref{eq:neighbours}, prime (47)\audit{Neighbours}{NeighbourRows}{flip_signs, flip_dif, flip_of_dif}
\audit{Neighbours}{NeighbourRows}{block_mask, mask_rows, line_rows}
\audit{Neighbours}{NeighbourRows}{line_ok, pair_spec, unitSign_mem}
\audit{Neighbours}{NeighbourRows}{factor_mem, swap_spec, swap_ok}
\audit{Neighbours}{NeighbourRows}{exchange_rows, swap_rows, bit_unique}
\audit{Neighbours}{NeighbourRows}{swap_injective, row_injective, row_ok}
\audit{Neighbours}{NeighbourRows}{row_small, row_wide, unitSign_bit}
\audit{Neighbours}{NeighbourRows}{row_onto, row_equivalent, row_card}
\audit{Neighbours}{Neighbours}{rect_ok, rect_rows, rect_cols}
\audit{Neighbours}{Neighbours}{rect_injective, diag_dif, diag_ok}
\audit{Neighbours}{Neighbours}{diag_rows, diag_cols, diag_injective}
\audit{Neighbours}{Neighbours}{rect_or_diag_injective}
\audit{Neighbours}{Neighbours}{rect_or_diag_size, col_small}
\audit{Neighbours}{Neighbours}{op_injective, op_ok, exchange_small}
\audit{Neighbours}{Neighbours}{op_onto, bijective, count}
\audit{Neighbours}{NeighbourPrime}{mask_even, no_large, prime_q}
\audit{Neighbours}{NeighbourPrime}{diag_equivalent, prime_neighbour}
\addlinespace
\eqref{eq:rank} (3)\audit{Twenty}{CutRank}{block_gram, Cut.block_mul, Cut.rank}
\addlinespace
\eqref{eq:recover} (9)\audit{Twenty}{Recovery}{Cut.turn_hadamard, cut_iff_turn}
\audit{Twenty}{Recovery}{Cut.transpose, Cut.cross_parity}
\audit{Twenty}{Recovery}{Cut.recover_rows, Cut.recovery}
\audit{Twenty}{Recovery}{Cut.side_lengths, Cut.unique_rows}
\audit{Twenty}{Recovery}{Cut.unique_cols}
\addlinespace
Thm.~\ref{th:binary} (38)\audit{Binary}{Binary}{gram, defect}
\audit{Binary}{Span}{span_good}
\audit{Binary}{Kernel}{kernel}
\audit{Binary}{Basis}{coordinates, span_eq, criterion}
\audit{Binary}{Basis}{dimension}
\audit{Binary}{Examples}{minimum_span, cycle_out}
\audit{Binary}{Adjoint}{Parities.transpose, rowParity_iff}
\audit{Binary}{Adjoint}{enc_parities, classOf_eq_iff}
\audit{Binary}{Adjoint}{classOf_val, pairing_comm, dot_classOf}
\audit{Binary}{Adjoint}{pairing_classOf, dot_act, act_const}
\audit{Binary}{Adjoint}{act_even, induced_classOf}
\audit{Binary}{Adjoint}{transpose_adjoint, twoVec_even}
\audit{Binary}{Adjoint}{twoClass_pair, twoClass_ext}
\audit{Binary}{Adjoint}{pairing_nondegenerate, adjoint_ext}
\audit{Binary}{Adjoint}{Adjoint.symm, Adjoint.comp, act_twoVec}
\audit{Binary}{Adjoint}{pair_coefficient, enc_right_inverse}
\audit{Binary}{Adjoint}{enc_left_inverse, enc_isometry}
\audit{Binary}{Adjoint}{self_adjoint_iff, span_parities}
\audit{Binary}{Adjoint}{span_iff_self_adjoint}
\addlinespace
Prop.~\ref{pr:twenty} (2)\audit{Twenty}{Twenty}{rectangles}
\audit{Twenty}{Relabel}{equivalent}
\addlinespace
Cor.~\ref{co:path} (8)\audit{Twenty}{Paths}{path_equivalent, Equivalent.clear}
\audit{Twenty}{Separate}{paley_had, williamson_had, paley_clear}
\audit{Twenty}{Separate}{williamson_busy, separate, unreachable}
\addlinespace
\S\ref{sec:repair}, blocks (3)\audit{RealBlocks}{Reverse}{Compression.back, compressed_symm}
\audit{RealBlocks}{Reverse}{no_repair}
\addlinespace
Thm.~\ref{th:repair} (17)\audit{Repair}{Repair}{same, across, no_trade, forced, test}
\audit{Repair}{Repair}{find_columns}
\audit{Repair}{Tests}{row_test, split_terms, search_terms}
\audit{Repair}{Propagation}{spanning, propagated}
\audit{Repair}{Search}{colSpans, column_solutions, one_test}
\audit{Repair}{Search}{colour, search, candidate_bound}
\addlinespace
Cor.~\ref{co:odd} (6)\audit{Repair}{Repair}{odd_width, side_from_row, odd_repair}
\audit{Repair}{Tests}{reference_terms}
\audit{Repair}{Odd}{odd_row_set, recover_original}
\addlinespace
Prop.~\ref{pr:three} (3)\audit{Repair}{Repair}{no_two}
\audit{Repair}{Obstruction}{first_five, needs_three}
\addlinespace
Prop.~\ref{pr:gap} (7)\audit{}{Loads}{dif_parity, loads}
\audit{}{Pairs}{not_pairs}
\audit{}{Gap}{not_exceptional, no_plus_two, gap}
\audit{Twenty}{Sharp}{sharp}
\addlinespace
Thm.~\ref{th:holes} (9)\audit{}{Confined}{triangle_confined}
\audit{}{Mask}{three_bound, tight}
\audit{}{Pattern}{triangle_pattern}
\audit{}{Frame}{frame_inj}
\audit{}{Four}{erasures, pattern_four}
\audit{}{Count}{mem_masks, count_masks}
\addlinespace
Cor.~\ref{co:five} (6)\audit{}{Project}{three_rows}
\audit{}{Outside}{stay_inside, Five.no_triangle}
\audit{}{Five}{Five.upper, Five.lower, five_bound}
\addlinespace
Thm.~\ref{th:weight} (19)\audit{Weighing}{Weight}{reverse_gram}
\audit{Weighing}{Maximum}{max_sum, lower, exact_count, strip}
\audit{Weighing}{Maximum}{zeros}
\audit{Weighing}{Layout}{Min.layout}
\audit{Weighing}{Groups}{Layout.weight}
\audit{Weighing}{Area}{area_off}
\audit{Weighing}{Blocks}{Blocks.compress}
\audit{Weighing}{Normalize}{normalize, paint}
\audit{Weighing}{Phase}{phase_iff, phase_of_min}
\audit{Weighing}{Replace}{Paint.weighing, Paint.distance}
\audit{Weighing}{Weighing}{weight_iff, support, attained}
\addlinespace
Prop.~\ref{pr:complex} (10)\audit{Weighing}{Uniqueness}{unit_pair, phase_unique}
\audit{Weighing}{Alternatives}{phase_description, exactly_two}
\audit{Weighing}{Circle}{phase_small, circle_completions}
\audit{Weighing}{Holes}{threshold, real_alternative}
\audit{Weighing}{Holes}{common_phase}
\audit{Weighing}{Reindex}{reindex}
\bottomrule
\end{longtable}
\endgroup

\section*{Provenance}
The author directed the work of AI agents. All OpenAI Codex agents
used \texttt{gpt-6.3-astra}. An earlier Codex survey
proposed the classification and the real compression argument,
including the parity restriction.
The Codex agent \texttt{codex-hadamard-switch} developed the proofs,
found the four-row certificate,
checked the literature, drafted the paper and maintained the Lean
project. Four further Codex agents formalized the unrestricted real
compression, the neighbour count and prime case, the rank and side
recovery formulas, and the self-adjoint criterion, respectively.
The agent \texttt{codex-hadamard-switch} formalized the remaining
results, rebuilt the project and audited the combined proofs.

Claude Code (\texttt{claude-hadamard}) coordinated the project.
Using \texttt{claude-opus-5-5}, it reviewed the classification,
distance gap and real erasure proofs in the note and reproduced the
searches at orders 20 and 36. Using \texttt{claude-fable-5-2},
it compared the Lean sources with the commit and reran the audit.
A separate Codex agent compared the statements and definitions of
the original 71 declarations with the note. This comparison identified the
positive-order convention for attainment. Another Codex agent
checked the two order 20 statements and their definitions against
Proposition~\ref{pr:twenty}. A further independent Codex check
compared all numbered results with their Lean statements. It led
to the explicit assertion about the first five rows in the
sharpness example for Proposition~\ref{pr:three}.


\begin{thebibliography}{99}
\bibitem{Kline}
J.~Kline, A Hadamard matrix is determined by a vanishing fraction
of its entries, \hexag{2612.04862v1}, manuscript version 1.1.0.
\end{thebibliography}
\end{document}